\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Grover search with an unknown number of solutions:\\certified constants}
\author{Sebastian Senge\\Independent Researcher}
\date{7 November 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a schedule for quantum search among $N$ items with an unknown number $t \ge 1$ of marked items, and certify its expected number of oracle queries, with one query counted for each classical check of a measured item.\\
As $t/N \to 0$, the expected number of queries is at most $1.1341\sqrt{N/t}$.\\
For every $N$ and every $t \le N/4$, it is at most $1.1676\sqrt{N/t}$, and a second choice of parameters gives $1.6740\sqrt{N/t}$ for every $t \le N$.\\
Quantum minimum finding of $N$ distinct values then needs at most $2.1094\sqrt{N}$ expected queries as $N \to \infty$, and at most $2.309\sqrt{N} + 69$ for every $N$.\\
The previous best proved constants are $9/4$ as $t/N \to 0$, $3.07$ for $t < N/4$, and about $4.19$ for minimum finding as implied by the analysis of [2], and the best numerical values known to us are about $1.32$ and $2.46$. The schedule draws a random offset on a geometric grid of iteration counts, and the bounds come from an exact computation in double precision with safety margins, which covers all $N$ and $t$ through a scaling argument for small $t/N$.
\end{abstract}

\section{Introduction}

Quantum search finds one of $t$ marked items among $N$ with $O(\sqrt{N/t})$ oracle queries. When $t$ is unknown, the standard method of [1] runs rounds of a random number of Grover iterations below a bound that grows geometrically, measures, and checks the measured item classically. It needs at most $\tfrac{9}{4}\sqrt{N/t}$ expected iterations as $t/N \to 0$ [1, proof of Theorem 3]. This search is the inner loop of quantum minimum finding [5] and of Grover adaptive search for binary optimization [3, 4], and its constant enters every resource estimate built on these methods. A careful recent analysis proves $9/4$ as $t/N \to 0$ and $9.2/3 \approx 3.07$ for $t < N/4$ with the checks counted [2, Eq. (3) and Eq. (10)]. For minimum finding it states a bound with leading term $5.3801\sqrt{N}$, and its Lemma 6 with Eq. (3) implies about $\tfrac{9}{4}\cdot 1.8600\sqrt{N} \approx 4.185\sqrt{N}$ as $N \to \infty$. All counts here are oracle queries, with $c_q = 1$ in the notation of [2]. With a tuned growth factor, the expected cost of the method of [1] is about $1.32\sqrt{N/t}$ numerically [3], and fixed-point search is conjectured to reach about $1.434\sqrt{N/t}$ [4].

We show the following.

\begin{theorem}\label{thm:main}
The schedule of Section~\ref{sec:alg} with parameters S finds a marked item with at most $1.1676\sqrt{N/t}$ expected oracle queries for all $N$ and $1 \le t \le N/4$, and with parameters U with at most $1.6740\sqrt{N/t}$ for all $1 \le t \le N$. For both, $\limsup_{t/N \to 0} \mathbb{E}[\text{queries}]\sqrt{t/N} \le 1.1341$. All queries are counted, including one query for each classical check.
\end{theorem}

\begin{corollary}\label{cor:min}
The threshold method of [5] with this search finds the minimum of $N$ distinct values with at most $2.1094\sqrt{N}\,(1 + o(1))$ expected queries, and at most $2.309\sqrt{N} + 69$ for every $N$, which is below the bound $6.3505\sqrt{N} + 2.8203$ of [2] for $N \ge 269$.
\end{corollary}

The bounds are certified by an exact computation (Section~\ref{sec:cert}), not by sampling. The computation is in double precision with explicit safety margins rather than in interval arithmetic with directed rounding. We also find numerically that among schedules with a fixed iteration count per round, ratios that repeat with period at most three, and a random offset, the best limit is $1.1315$ (Remark~\ref{rem:opt}), so the window used for the proof costs about $0.2$ percent.

\section{The algorithm}\label{sec:alg}

Let $t/N = \sin^2\theta$ with $\theta \in (0, \pi/2]$. Measuring the state after $k$ Grover iterations on the uniform superposition gives a marked item with probability $\sin^2((2k+1)\theta)$ [1]. The parameters are a growth factor $\lambda$, a window fraction $\alpha$, a number of offsets $M$, a start value $c$, a minimum window $h_0$ and a number $k_0$ of initial classical samples.

\begin{enumerate}
\item Draw $u$ uniformly from $\{0, \dots, M-1\}$ and set $U = (u + 1/2)/M$.
\item Make $k_0$ classical samples, each a uniformly random item checked with one query.
\item For $i = 0, 1, 2, \dots$: let $m = c\lambda^{i+U}$, $a = \lfloor \alpha m \rfloor$, $h = \max(h_0, \lceil m \rceil - a)$. Draw $k$ uniformly from $\{a, \dots, a+h-1\}$, apply $k$ Grover iterations to the uniform superposition, measure and check the result. This costs $k + 1$ queries.
\item Stop at the first marked item.
\end{enumerate}

We use $\lambda = 1.59$, $\alpha = 0.95$, $M = 64$, and
\begin{itemize}
\item parameters S: $c = 1$, $h_0 = 1$, $k_0 = 0$;
\item parameters U: $c = 0.2$, $h_0 = 2$, $k_0 = 2$.
\end{itemize}

Averaging $\cos^2((2k+1)\theta)$ over the window gives the failure probability of a round,
\begin{equation}\label{eq:q}
q = \frac{1}{2} + \frac{\sin(4(a+h)\theta) - \sin(4a\theta)}{4h\sin 2\theta}
  = \frac{1}{2} - \frac{\sin(4(a+h)\delta) - \sin(4a\delta)}{4h\sin 2\delta},\qquad \delta = \frac{\pi}{2} - \theta,
\end{equation}
and its expected cost is $w = a + (h-1)/2 + 1$. A classical sample fails with probability $\cos^2\theta$. Hence
\[
E(\theta) = \frac{1}{M}\sum_{u} \sum_{i} w_{u,i} \prod_{j < i} q_{u,j}(\theta),
\]
with the classical samples as the first rounds.

\section{The certificate}\label{sec:cert}

We bound $\sin\theta \cdot E(\theta)$ from above on four parts of $(0, \pi/2]$.

\paragraph{Small angles, $\theta \le \theta_L = 10^{-8}$.} Put $y = m\theta$. For a round with $m \ge 60$ we have $h = \lceil m \rceil - \lfloor \alpha m \rfloor$, so in \eqref{eq:q} the arguments $A = 4a\theta$ and $B = 4(a+h)\theta$ satisfy $A \in [4\alpha y - 4\theta_L, 4\alpha y]$ and $B \in [4y, 4y + 4\theta_L]$, and
\[
q = \frac{1}{2} + g\,\frac{\theta}{\sin 2\theta}, \qquad g = \frac{\sin B - \sin A}{B - A}, \qquad \frac{\theta}{\sin 2\theta} \in \Big[\frac{1}{2}, \frac{1 + \theta_L^2}{2}\Big].
\]
So $q \le Q^+(y)$ for a function $Q^+$ that does not depend on $\theta \le \theta_L$. The cost satisfies $\theta w \le \tfrac{1+\alpha}{2}y + \theta$. Rounds with $m < 60$ enter only through their cost, and dropping their failure factors, which are at most one, can only increase the bound. The values $y$ of all offsets form one lattice $\{\psi\lambda^{n + u/M}\}$ with $\psi$ proportional to $c\theta$, and replacing $\theta$ by $\theta\lambda^{1/M}$ only permutes the offsets of the rounds with $y \ge 60\theta_L$, the only ones whose failure factors enter the bound. Hence
\[
\theta E(\theta) \le \frac{1+\alpha}{2}\, G(\psi) + \varepsilon(\theta_L),
\]
where $G$ is periodic in $\log\psi$ with period $(\log\lambda)/M$, and $\varepsilon$ collects the cost of the small rounds, the $+\theta$ per round and the lattice values below $60\theta_L$; it is at most $3\cdot 10^{-6}$. Rounds with $y \ge 400$ are bounded by a geometric series with ratio $\lambda(1/2 + 1/(4(1-\alpha)y)) < 1$. We bound $G$ on $4000$ cells of one period by interval evaluation of $Q^+$, and obtain $\sup_{\theta \le \theta_L} \theta E(\theta) \le 1.13406$. Since $\sin\theta \le \theta$, this gives the limit in Theorem~\ref{thm:main}.

\paragraph{Middle range.} For $\theta_L \le \theta \le \pi/4$ we use $1.8\cdot 10^5$ geometric cells of relative width $10^{-4}$, and for $\theta \ge \pi/4$ the second form of \eqref{eq:q} on $6.7\cdot 10^4$ cells in $\delta \ge 10^{-3}$. On a cell, each sine is replaced by its exact range over the cell's arguments, and $q$ by the resulting upper bound. Every later round has $h \ge (1-\alpha)m$, so once $1/2 + 1/(2(1-\alpha)m\sin 2x) \le 0.58$ at the lower end $x$ of the cell, the remaining cost is at most the current survival times $m/(1 - 0.58\lambda) + 1/(1 - 0.58)$.

\paragraph{Near $t = N$, $\delta \le 10^{-3}$, parameters U.} The two classical samples fail with probability $\sin^2\delta \le \delta^2$ each. The rounds before the tail of the previous paragraph cost $O(1/\delta)$ in total, which gives $E \le 1 + \delta^2 + O(\delta^3) \le 1.0000033$.

\paragraph{Numerics.} Every interval end of a sine and every failure probability is widened by $10^{-12}$, and the final bounds are multiplied by $1 + 10^{-9}$. The results are in Table~\ref{tab:cert}. On cells of width zero, the bound agrees with the exact expectation at random angles to within the factor $1 + 10^{-9}$.

\begin{table}[t]
\centering
\begin{tabular}{lcc}
\toprule
Range & Parameters S & Parameters U \\
\midrule
$\theta \le 10^{-8}$ & $1.13406$ & $1.13406$ \\
$t/N \le 10^{-4}$ & $1.15817$ & $1.24120$ \\
$t/N \le 10^{-2}$ & $1.16752$ & $1.56746$ \\
$t/N \le 1/4$ & $1.16752$ & $1.61393$ \\
all $t$ & & $1.67395$ \\
\bottomrule
\end{tabular}
\caption{Certified upper bounds on $\mathbb{E}[\text{queries}]\sqrt{t/N}$.}
\label{tab:cert}
\end{table}

\section{Minimum finding}

In the threshold method of [5], the current threshold is replaced by a uniformly random item below it, found by the search. Every round of the search is symmetric in the marked items, so the item found is uniform among them, and the item of rank $r$ becomes the threshold with probability $1/r$. With the threshold at rank $r$, the search runs with $t = r - 1$ marked items. The expected number of queries until the threshold is the minimum is therefore at most
\[
1 + \sum_{t=1}^{N-1} \frac{E(N, t)}{t+1}, \qquad E(N,t) \le C(t/N)\sqrt{N/t}.
\]
With the uniform bound $C \le 1.6740$ of parameters U, dominated convergence gives the limit $1.13406 \sum_{t \ge 1} \frac{1}{(t+1)\sqrt{t}} = 1.13406 \cdot 1.86003 \le 2.1094$. For every $N$, the bounds of Table~\ref{tab:cert} and $\sum_{t > T} \frac{1}{(t+1)\sqrt t} \le 2/\sqrt{T}$ give
\[
1 + \sqrt{N}\Big(1.2412 \cdot 1.86003 + \frac{2(1.5675 - 1.2412)}{\sqrt{N \cdot 10^{-4}}} + \frac{2(1.6740 - 1.5675)}{\sqrt{N\cdot 10^{-2}}}\Big) \le 2.309\sqrt{N} + 69.
\]

\section{Optimality within the class}

\begin{remark}\label{rem:opt}
For small $\theta$, a schedule with a fixed number $k = y/\theta$ of iterations in each round and a uniformly random offset over one period of its ratios has the limit
\[
C = \int_0^1 \sum_{i} y_i \prod_{j<i} \cos^2(2y_j)\, dU,
\]
which does not depend on $\theta$. Numerical optimization gives $C = 1.13151$ at the constant ratio $1.5946$, and periods two and three of the ratios give no gain. By the minimax principle, a uniform prior on $\log\theta$ turns the random offset into an average over one period, so we expect $1.1315$ to be close to the best constant for restarting search with unknown $t$. We have not proved this.
\end{remark}

For known $t$, restarting search needs about $0.690\sqrt{N/t}$ [1]. Lower bounds with explicit constants for unknown $t$ are not covered here.

\section{Checks and limits}

A Monte Carlo of the algorithm, with $20000$ runs per case, agrees with the exact expectation within the statistical error, for example $1.1376 \pm 0.0049$ against $1.1471$ for $N = 2^{20}$, $t = 1$ and parameters U. The certificate is not formalized. It does not cover minimum finding with repeated values or noisy hardware. For $t \ge N/4$, the absolute bound $2.0344$ of [2] is stronger than the bound of parameters U.

\section*{Use of AI}

The results, the proofs, the programs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims and is responsible for the content.

\section*{Code}

The scripts and certified values are in the folder \texttt{grover-search-constants} of the repository\\\url{https://github.com/ssenge/LAIF}.

\section*{References}

\begin{enumerate}
\item[{[1]}] M. Boyer, G. Brassard, P. H{\o}yer, A. Tapp. Tight bounds on quantum searching. Fortschritte der Physik 46, 493-505 (1998), arXiv:quant-ph/9605034.
\item[{[2]}] C. Cade, M. Folkertsma, I. Niesen, J. Weggemans. Quantifying Grover speed-ups beyond asymptotic analysis. Quantum 7, 1133 (2023), arXiv:2203.04975.
\item[{[3]}] W. P. Baritompa, D. W. Bulger, G. R. Wood. Grover's quantum algorithm applied to global optimization. SIAM Journal on Optimization 15(4), 1170-1184 (2005).
\item[{[4]}] \'A. Nagy, J. Park, C. Zhang, A. Acharya, A. Khan. Fixed-point Grover adaptive search for quadratic binary optimization problems. arXiv:2311.05592.
\item[{[5]}] C. D{\"u}rr, P. H{\o}yer. A quantum algorithm for finding the minimum. arXiv:quant-ph/9607014.
\end{enumerate}

\end{document}